\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={The chromatic number of the zero-divisor graph of 3 x 3 matrices over a finite field},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\T}{^{\mathsf T}}

\title{The chromatic number of the zero-divisor graph of\\ $3\times3$ matrices over a finite field}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}
The zero-divisor graph of the matrix ring $M_3(\F_q)$ has clique number $2q^2-q+2$. We show that its chromatic number is at least $(q^2-1)(q^2+q+1)/(q\sqrt q+1)$, which is of order $q^{5/2}$, and that for square $q$ it is $O(q^{5/2}\log q)$. Hence the ratio of the chromatic number to the clique number is unbounded as $q$ grows, in contrast with $M_2(\F_q)$, where it tends to $1$. The lower bound is a short count in the projective plane; the upper bound covers the square-zero matrices of rank one by conjugates of an independent set given by the Hermitian unital. Both are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
For a ring $A$ let $\Gamma(A)$ be the graph whose vertices are the nonzero zero divisors of $A$, two distinct vertices $x,y$ being adjacent if $xy=0$ or $yx=0$, and let $\chi$ and $\omega$ be its chromatic and clique numbers. Beck~\cite{beck} conjectured that $\chi=\omega$ for commutative rings, which is not true in general; zero-divisor graphs of noncommutative finite rings were studied by Akbari and Mohammadian~\cite{am}. Recently Asensio, Garc\'\i a-Marco and Knauer~\cite{agk} proved that $\chi$ is bounded by a function of $\omega$ for all rings, and that no such function can be polynomial, already for finite commutative rings. The question addressed here is how $\chi$ and $\omega$ compare for the simplest family of full matrix rings.

For $M_2(\F_q)$ one has $\omega=q+1$ and $\chi=q-1+k$, where $k$ is the least integer with $\binom{k}{\lfloor k/2\rfloor}\ge q+1$~\cite{m2}; thus $\chi/\omega\to1$. For $M_3(\F_q)$ the clique number is $\omega=2q^2-q+2$~\cite{pir}.

\begin{theorem}\label{main}
For every prime power $q$,
\[\chi(\Gamma(M_3(\F_q)))\ \ge\ \frac{(q^2-1)(q^2+q+1)}{q\sqrt q+1}.\]
\end{theorem}

\begin{corollary}\label{cor}
If $C\ge0$ is an integer and $q>16C^2$, then $\chi(\Gamma(M_3(\F_q)))>C\,\omega(\Gamma(M_3(\F_q)))$.
\end{corollary}

\begin{theorem}\label{upper}
Let $q=r^2$ and $n=(q^2-1)(q^2+q+1)$. Then
\[\chi(\Gamma(M_3(\F_q)))\ \le\ \Big(\Big\lfloor\frac{n}{r^3-r}\Big\rfloor+1\Big)\big(\lfloor\log_2 n\rfloor+1\big)+q^2+q+2.\]
\end{theorem}

Together with Theorem~\ref{main} this gives $\chi(\Gamma(M_3(\F_q)))=q^{5/2}$ up to a factor $O(\log q)$ for square $q$.

\section{The lower bound}
Let $S$ be the set of matrices $x=uv\T$ with $u,v\in\F_q^3\setminus\{0\}$ and $v\T u=0$, that is, the matrices of rank one with $x^2=0$. All of them are vertices of $\Gamma(M_3(\F_q))$. There are $(q^3-1)(q^2-1)$ pairs $(u,v)$, and each matrix arises from $q-1$ of them, so $|S|=(q^2-1)(q^2+q+1)$. Theorem~\ref{main} follows from the next lemma, applied to the colour classes inside $S$.

\begin{lemma}\label{ind}
An independent subset $I\subseteq S$ has at most $q\sqrt q+1$ elements.
\end{lemma}
\begin{proof}
Write $x=u_xv_x\T$ for $x\in I$ and put $m=|I|$; we may assume $m\ge1$. For distinct $x,y\in I$ we have $xy=(v_x\T u_y)\,u_xv_y\T\ne0$, so $v_x\T u_y\ne0$. Since $v_x\T u_x=0$, the vectors $u_x$ and $u_y$ are linearly independent. For $w\in\F_q^3\setminus\{0\}$ let $n(w)=\#\{x\in I: w\T u_x=0\}$. A nonzero vector $u$ has $q^2-1$ nonzero vectors orthogonal to it, and two independent vectors have $q-1$ common ones. Therefore
\[\sum_w n(w)=m(q^2-1),\qquad\sum_w n(w)^2=m(q^2-1)+m(m-1)(q-1).\]
If $w=cv_x$ with $c\ne0$ and $x\in I$, then $n(w)=1$, and these $(q-1)m$ vectors are distinct. Let $W$ be the set of the remaining nonzero vectors. Then $|W|=q^3-1-(q-1)m=(q-1)(q^2+q+1-m)$ and
\[\sum_{w\in W}n(w)=(q-1)mq,\qquad\sum_{w\in W}n(w)^2=(q-1)m(q+m-1).\]
By the Cauchy--Schwarz inequality $\big(\sum_Wn\big)^2\le|W|\sum_Wn^2$, which after division by $(q-1)^2m$ reads
\[mq^2\le(q^2+q+1-m)(q+m-1).\]
This simplifies to $(m-1)^2\le q^3$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor}]
Put $s=\lfloor q\sqrt q\rfloor$ and assume $C\ge1$. Since $q>16C^2$ we have $(2C(s+1))^2\le16C^2s^2\le16C^2q^3<q^4$, so $2C(s+1)<q^2$. Also $(q^2-1)(q^2+q+1)\ge q^4$ and $\omega\le 2q^2$. By Lemma~\ref{ind}, $\chi\ge q^4/(s+1)>2Cq^2\ge C\omega$. The case $C=0$ is clear.
\end{proof}

\section{The upper bound}
Let $q=r^2$ and write $\bar a=a^r$, an automorphism of $\F_q$ of order $2$.

\begin{lemma}\label{unital}
The set $S$ contains an independent set of at least $r^3-r$ elements.
\end{lemma}
\begin{proof}
Let $U$ be the set of vectors $u=(a,b,1)\T$ with $a^{r+1}+b^{r+1}+1=0$, that is, with $\bar u\T u=0$. The norm $a\mapsto a^{r+1}$ takes every nonzero element of $\F_r$ exactly $r+1$ times. So a given $b$ admits $r+1$ values of $a$ if $b^{r+1}\ne-1$ and one value ($a=0$) otherwise, and there are at most $r+1$ elements $b$ of the second kind. Hence $|U|\ge r^3-r$. For $u\in U$ the matrix $x_u=u\bar u\T$ lies in $S$. Let $u,v\in U$ with $x_ux_v=0$, so that $\bar u\T v=0$, and then also $\bar v\T u=0$. If $u,v$ were linearly independent, both $\bar u$ and $\bar v$ would be orthogonal to $u$ and $v$, hence proportional to one another; their last coordinates are $1$, so $\bar u=\bar v$ and $u=v$, a contradiction. Thus $u,v$ are proportional and therefore equal. Consequently the matrices $x_u$ are distinct and form an independent set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{upper}]
The group $\mathrm{GL}_3(\F_q)$ acts on $S$ by conjugation, preserving adjacency, and the action is transitive because all matrices of rank one with square zero have the same Jordan form. Let $I$ be the set of Lemma~\ref{unital}, $a=|I|$, and recall $|S|=n$. For any $V\subseteq S$ the average of $|V\cap gIg^{-1}|$ over $g\in\mathrm{GL}_3(\F_q)$ is $|V|\,a/n$. Choosing conjugates of $I$ one after another, each time covering at least this many of the elements not yet covered, after $k$ steps at most $n(1-a/n)^k$ elements remain. Put $m=\lfloor n/a\rfloor+1$. By Bernoulli's inequality $(1-a/n)^m\le\frac12$, so for $k=m(\lfloor\log_2 n\rfloor+1)$ fewer than one element remains. Hence $S$ can be coloured with $k$ colours.

A vertex of rank one outside $S$ is $x=uv\T$ with $v\T u\ne0$; colour it by the point spanned by $v$. Two such matrices of the same colour satisfy $v'=cv$ with $c\ne0$, and then $v\T u'=c^{-1}v'^{\mathsf T}u'\ne0$ and $v'^{\mathsf T}u=c\,v\T u\ne0$, so neither product vanishes. This uses $q^2+q+1$ further colours. Finally two matrices of rank $2$ have nonzero product, since $2+2>3$, so all vertices of rank $2$ receive one more colour.
\end{proof}

\begin{remark}
The set $S$ records incident point--line pairs of the projective plane of order $q$, and an independent subset of $S$ is an induced matching of the incidence graph; the matrices $x_u$ correspond to the points of the Hermitian unital with their tangent lines. We do not know whether the factor $\log q$ can be removed, or what happens when $q$ is not a square.
\end{remark}

\section{Formal verification}
Theorems~\ref{main} and~\ref{upper} and Corollary~\ref{cor} are verified in Lean~4 (v4.36.0, Mathlib v4.36.0), in the repository and at the commit
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
\texttt{42e6cbd1120cfb05a47bce0a26de6745736c0a99}
\end{center}
The theorems are
\begin{center}
\texttt{indep\_card},\quad\texttt{le\_chromaticNumber},\quad\texttt{mul\_cliqueNum\_lt\_chromaticNumber}\\
in \texttt{Proofs/ZdgM3Chi.lean}, and \texttt{colorable\_of\_card\_sq} in \texttt{Proofs/ZdgM3Up.lean}.
\end{center}
The clique number is \texttt{ZdgMat3.cliqueNum\_mzdg} in the same repository. Only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} are used.

\section*{Acknowledgments}
This note was primarily generated with Claude and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.


\begin{thebibliography}{9}\raggedright\small
\bibitem{am} S.~Akbari and A.~Mohammadian, \emph{On zero-divisor graphs of finite rings}, J.~Algebra 314 (2007), 168--184. \href{https://doi.org/10.1016/j.jalgebra.2007.02.051}{DOI~10.1016/j.jalgebra.2007.02.051}.
\bibitem{agk} S.~Asensio, I.~Garc\'\i a-Marco and K.~Knauer, \emph{Rings are $\chi$-bounded}, arXiv:2609.17401, 2026.
\bibitem{beck} I.~Beck, \emph{Coloring of commutative rings}, J.~Algebra 116 (1988), 208--226. \href{https://doi.org/10.1016/0021-8693(88)90202-5}{DOI~10.1016/0021-8693(88)90202-5}.
\bibitem{pir} Y.~Liu (responsible person; primarily AI-generated), \emph{Clique numbers of zero-divisor graphs of matrices over finite principal ideal rings}, preprint, Zenodo, 2027. \href{https://doi.org/10.5281/zenodo.25854998}{DOI~10.5281/zenodo.25854998}.
\bibitem{m2} Y.~Liu (responsible person; primarily AI-generated), \emph{Chromatic numbers of zero-divisor graphs of $2\times2$ matrices over principal ideal rings}, preprint, Zenodo, 2027. \href{https://doi.org/10.5281/zenodo.25858967}{DOI~10.5281/zenodo.25858967}.
\end{thebibliography}
\end{document}